\documentclass[11pt]{article}

\usepackage[a4paper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{tikz}
\usepackage{tikzpagenodes}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{pdftitle={Euclidean Transport of Multiplication},pdfauthor={F. D. W. Heidenthal-K\"onig},pdflang={en}}

\newcounter{changemark}
\newcommand{\MarginInsertionGlyph}{%
  \begin{tikzpicture}[x=.78ex,y=.78ex,baseline=-.45ex]
    \node[font=\scriptsize\sffamily,inner sep=0pt,outer sep=0pt,text=black!35]
      at (0,1.08) {a};
    \draw[draw=black!35,line width=.52pt,line cap=round,line join=round]
      (-.72,.28)--(0,-.50)--(.72,.28);
  \end{tikzpicture}%
}
\newcommand{\ChangeStart}{%
  \stepcounter{changemark}%
  \tikz[remember picture,overlay]\coordinate (changestart-\arabic{changemark});%
  \begin{tikzpicture}[remember picture,overlay]
    \node[anchor=center,inner sep=0pt,font=\normalsize\ttfamily,text=black!35] at
      ([xshift=12mm]current page.west |- changestart-\arabic{changemark}) {\_};
  \end{tikzpicture}%
}
\newcommand{\ChangeEnd}{%
  \tikz[remember picture,overlay]\coordinate (changeend-\arabic{changemark});%
  \begin{tikzpicture}[remember picture,overlay]
    \node[anchor=center,inner sep=0pt,font=\normalsize\ttfamily,text=black!35] at
      ([xshift=-12mm]current page.east |- changeend-\arabic{changemark}) {\_};
  \end{tikzpicture}%
}

\title{Euclidean Transport of Multiplication}
\author{F. D. W. Heidenthal-K\"onig\enspace\enspace\textit{in}\enspace\enspace D\kern0.141em I\kern0.141em A\kern0.141em L\kern0.141em O\kern0.141em G\kern0.141em U\kern0.141em E}
\date{28 March 2026}

\newtheorem{proposition}{Proposition}
\newtheorem{corollary}{Corollary}
\newtheorem{remark}{Remark}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\theoremstyle{remark}
\newtheorem*{EDMTcomplementremark}{Remark}
\newcommand{\ComplementStartMark}{%
  \tikz[remember picture,overlay,baseline]{%
    \coordinate (compstart) at (0,0);%
    \node[anchor=east,inner sep=0pt,text=black,font=\normalsize\bfseries]
      at ([xshift=-4mm]current page text area.west |- compstart) {\_};%
  }%
}
\newcommand{\ComplementEndMark}{%
  \tikz[remember picture,overlay,baseline]{%
    \coordinate (compend) at (0,0);%
    \node[anchor=west,inner sep=0pt,text=black,font=\normalsize\bfseries]
      at ([xshift=4mm]current page text area.east |- compend) {\_};%
  }%
}

\newcommand{\ind}[1]{\mathbf 1_{\{#1\}}}

\begin{document}

\maketitle
\begin{tikzpicture}[remember picture,overlay]
\node[
  anchor=north west,
  align=left,
  font=\footnotesize\sffamily,
  text=black!80
] at ([xshift=10mm,yshift=-8mm]current page.north west) {
  \textit{D\'epos\'e le} 28 mars 2026. DOI de version : 10.5281/zenodo.19273837.\\
  \textit{Version canonique :} 15 septembre 2026. DOI de r\'ef\'erence : 10.5281/zenodo.22759071.\\
  1 novembre 2026. \textit{\'Etat : version canonique pr\'ecis\'ee.}
};
\end{tikzpicture}

\begin{tikzpicture}[remember picture,overlay]
  \node[anchor=center,inner sep=0pt] at
    ([xshift=4.5mm,yshift=-19.9mm]current page.north west) {\MarginInsertionGlyph};
\end{tikzpicture}

\begin{center}
\small\itshape
Pour M.\,J.\,H., f\"ur M.\,M., pour E.\,C.\,H., f\"ur F.\,K.
\end{center}

\begin{abstract}
For integers \(n\ge1\) and \(d\ge1\), consider products
\[
x_1x_2\cdots x_d,
\qquad
0\le x_1,\dots,x_d<n,
\]
and write each such product in Euclidean form
\[
x_1x_2\cdots x_d=qn+r,
\qquad
q\ge0,\quad 0\le r<n.
\]
We record the joint distribution of quotient--remainder pairs by the array
\[
A_d(n,q,r)
=
\#\left\{
(x_1,\dots,x_d):
0\le x_1,\dots,x_d<n,\
x_1x_2\cdots x_d=qn+r
\right\}.
\]
This extends the Euclidean decomposition of the multiplication table to
arbitrary multiplicative rank. We show that, for a fixed nonnegative integer
\(m\), its Euclidean coordinates transform under the base change
\(n\mapsto n+1\) by a rank-independent transport map
\[
(q,r)\longmapsto(Q,R),
\]
with
\[
R\equiv r-q\pmod{n+1}.
\]

\clearpage

Thus any multiplicative occupancy array inherits the same transport on its
interior mass. The only rank-dependent part is the support and multiplicity
structure of represented products, together with the boundary contributions
created when the base increases.
\end{abstract}

\section{Definition}

Let \(n\ge1\) and \(d\ge1\). Define
\[
A_d(n,q,r)
=
\#\left\{
(x_1,\dots,x_d):
0\le x_1,\dots,x_d<n,\
x_1x_2\cdots x_d=qn+r
\right\},
\]
for integers \(q\ge0\) and \(0\le r<n\).
Equivalently, if
\[
m=x_1x_2\cdots x_d,
\]
then
\[
(q,r)
=
\bigl(\lfloor m/n\rfloor,\ m\bmod n\bigr),
\]
so that
\[
m=qn+r.
\]
Thus \(A_d(n,q,r)\) records the joint quotient--remainder distribution of
\(d\)-fold products in the box
\[
0\le x_1,\dots,x_d<n.
\]

\noindent
Each \(d\)-tuple determines exactly one pair \((q,r)\), hence
\[
\sum_{q\ge0}\sum_{r=0}^{n-1}A_d(n,q,r)=n^d.
\]
Since
\[
0\le x_1x_2\cdots x_d\le(n-1)^d,
\]
we also have
\[
A_d(n,q,r)=0
\qquad\text{whenever}\qquad
qn+r>(n-1)^d.
\]
Therefore the outer sum over \(q\) is finite, and may equivalently be written
as
\[
\sum_{q=0}^{\lfloor (n-1)^d/n\rfloor}
\sum_{r=0}^{n-1}A_d(n,q,r)
=
n^d.
\]

\noindent
We also define the support by
\[
S_d(n,m)
=
\begin{cases}
1,
&
\text{if }m=x_1x_2\cdots x_d
\text{ for some }0\le x_1,\dots,x_d<n,
\\[0.4em]
0,
&
\text{otherwise},
\end{cases}
\]
for integers
\[
0\le m\le(n-1)^d.
\]
Equivalently,
\[
S_d(n,m)=1
\quad\Longleftrightarrow\quad
A_d\bigl(n,\lfloor m/n\rfloor,\ m\bmod n\bigr)>0.
\]

\begin{remark}
This note uses the zero-based convention
\[
0\le x_1,\dots,x_d<n.
\]
\end{remark}

\clearpage
\thispagestyle{empty}
\vspace*{\fill}

\begin{center}
Euclid, Euler, Dirichlet, Pillai, Erd\H{o}s, Ford, and others.
\end{center}

\vspace*{\fill}
\clearpage

\section{Transport of Euclidean coordinates}

The essential point is that transport is a property of Euclidean base change
for a fixed nonnegative integer.

\begin{proposition}
Let \(m\) be a fixed nonnegative integer, and suppose that at level \(n\) one
has
\[
m=qn+r,
\qquad
q\ge0,\quad 0\le r<n.
\]
Then at level \(n+1\) there exist unique integers \(Q\ge0\) and
\(0\le R<n+1\) such that
\[
m=Q(n+1)+R,
\]
and they are given by
\[
Q
=
\left\lfloor\frac{qn+r}{n+1}\right\rfloor,
\qquad
R
=
qn+r-Q(n+1).
\]
Equivalently, if
\[
k
=
\left\lfloor\frac{r-q}{n+1}\right\rfloor,
\]
then
\[
Q=q+k,
\qquad
R=r-q-k(n+1).
\]
Thus
\[
R\equiv r-q\pmod{n+1}.
\]
\end{proposition}

\begin{proof}
From
\[
m=qn+r
\]
we obtain
\[
m=q(n+1)+(r-q).
\]
The Euclidean decomposition at level \(n+1\) is obtained by reducing
\(r-q\) modulo \(n+1\). Thus
\[
Q
=
\left\lfloor\frac{qn+r}{n+1}\right\rfloor,
\qquad
R
=
qn+r-Q(n+1).
\]
Equivalently, if
\[
k
=
\left\lfloor\frac{r-q}{n+1}\right\rfloor,
\]
then
\[
r-q=k(n+1)+R,
\qquad
0\le R<n+1.
\]
Hence
\[
m
=
q(n+1)+(r-q)
=
(q+k)(n+1)+R.
\]
Therefore
\[
Q=q+k,
\qquad
R=r-q-k(n+1).
\]
The congruence
\[
R\equiv r-q\pmod{n+1}
\]
is immediate.
\end{proof}

\begin{corollary}
The transport map
\[
\Phi_n(q,r)
:=
\left(
\left\lfloor\frac{qn+r}{n+1}\right\rfloor,\
qn+r-(n+1)
\left\lfloor\frac{qn+r}{n+1}\right\rfloor
\right)
\]
is independent of multiplicative rank \(d\).
Equivalently, if
\[
k
=
\left\lfloor\frac{r-q}{n+1}\right\rfloor,
\]
then
\[
\Phi_n(q,r)
=
\bigl(q+k,\ r-q-k(n+1)\bigr).
\]
\end{corollary}

\begin{proof}
The map depends only on the identity
\[
m=qn+r
\]
for a fixed nonnegative integer \(m\), and not on the particular way in which
\(m\) arises as a product
\[
m=x_1x_2\cdots x_d.
\]
\end{proof}

\begin{proposition}
Let \(m\) be a fixed nonnegative integer, and suppose that at level \(n+1\)
one has
\[
m=Q(n+1)+R,
\qquad
Q\ge0,\quad 0\le R<n+1.
\]
Then at level \(n\) there exist unique integers \(q\ge0\) and \(0\le r<n\)
such that
\[
m=qn+r,
\]
and they are given by
\[
q
=
\left\lfloor\frac{Q(n+1)+R}{n}\right\rfloor,
\qquad
r
=
Q(n+1)+R-qn.
\]
Equivalently, if
\[
\ell
=
\left\lfloor\frac{Q+R}{n}\right\rfloor,
\]
then
\[
q=Q+\ell,
\qquad
r=Q+R-\ell n.
\]
Thus
\[
r\equiv Q+R\pmod n.
\]
\end{proposition}

\begin{proof}
From
\[
m=Q(n+1)+R
\]
we obtain
\[
m=Qn+(Q+R).
\]

\clearpage

The Euclidean decomposition at level \(n\) is therefore obtained by reducing
\(Q+R\) modulo \(n\). Thus
\[
q
=
\left\lfloor\frac{Q(n+1)+R}{n}\right\rfloor,
\qquad
r
=
Q(n+1)+R-qn.
\]
Equivalently, if
\[
\ell
=
\left\lfloor\frac{Q+R}{n}\right\rfloor,
\]
then
\[
Q+R=\ell n+r,
\qquad
0\le r<n.
\]
Hence
\[
m
=
Qn+(Q+R)
=
(Q+\ell)n+r.
\]
Therefore
\[
q=Q+\ell,
\qquad
r=Q+R-\ell n.
\]
The congruence
\[
r\equiv Q+R\pmod n
\]
is immediate.
\end{proof}

\begin{remark}
This gives the reverse Euclidean re-expression for a fixed nonnegative
integer. At the level of the \(d\)-fold multiplication table, however,
reverse transport alone does not undo the evolution:
newly admitted boundary tuples have no preimage under the natural 
inclusion
\[
\{0,\ldots,n-1\}^d
\hookrightarrow
\{0,\ldots,n\}^d.
\]

\begin{center}
\textit{Reversible in arithmetic, irreversible in occupancy.}
\end{center}
\end{remark}

\begin{remark}
The earlier two-case expression
\[
(Q,R)
=
\begin{cases}
(q,\ r-q),
&
\text{if }r\ge q,
\\[1mm]
(q-1,\ n+1+r-q),
&
\text{if }r<q,
\end{cases}
\]
is valid whenever at most one correction by a single copy of \(n+1\) is
required, equivalently whenever
\[
-(n+1)\le r-q<n+1.
\]

In the zero-based two-dimensional setting with \(n\ge2\), one has
\[
0\le ij\le(n-1)^2,
\]
and hence
\[
q
=
\left\lfloor\frac{ij}{n}\right\rfloor
\le
\left\lfloor\frac{(n-1)^2}{n}\right\rfloor
=
n-2.
\]
Therefore
\[
r-q\ge-(n-2),
\]
so the required condition is automatically satisfied.

For \(n=1\), the only product is \(0\), with
\[
q=r=0,
\]
and the two-case expression holds trivially.
Thus the two-case expression is valid throughout the bounded zero-based
two-dimensional setting, but it does not hold in full generality for arbitrary
rank \(d\), where the quotient \(q\) may greatly exceed \(n\).
\end{remark}

\begin{remark}
Among interior products, those divisible by \(n+1\) are exactly the ones whose
transported cell at level \(n+1\) has remainder \(0\).

In the bounded zero-based two-dimensional setting with \(n\ge2\), one has
\[
-(n-2)\le r-q\le n-1.
\]
The only multiple of \(n+1\) in this interval is \(0\). Consequently,
\[
R=0
\quad\Longleftrightarrow\quad
r-q=0
\quad\Longleftrightarrow\quad
q=r.
\]
For \(n=1\), the same conclusion holds trivially.
\end{remark}

\noindent
\ChangeStart
More generally, without the bounded rank-two restriction,
\[
R=0
\quad\Longleftrightarrow\quad
q=r+h(n+1)
\quad\text{for some }h\in\mathbb Z_{\ge0}.
\]
For such an address,
\[
\Phi_n\bigl(r+h(n+1),r\bigr)=(r+hn,0).
\]
Indeed, \(R=0\) is equivalent to \(r-q\) being a multiple of \(n+1\); since
\(r-q<n+1\), that multiple is necessarily \(-h(n+1)\) for some \(h\ge0\).
\ChangeEnd

\section{Interior transport and boundary mass}

Every tuple
\[
(x_1,\dots,x_d),
\qquad
0\le x_1,\dots,x_d<n,
\]
remains admissible at level \(n+1\). Its occupied cell moves under the
rank-independent map \(\Phi_n\).

\noindent
We write
\[
A_d^{\circ}(n+1,Q,R)
\]
for the inherited interior mass and
\[
A_d^{\partial}(n+1,Q,R)
\]
for the boundary mass.
Define
\[
A_d^{\circ}(n+1,Q,R)
:=
\sum_{\Phi_n(q,r)=(Q,R)}
A_d(n,q,r).
\]
Thus \(A_d^{\circ}(n+1,Q,R)\) is the pushforward of
\(A_d(n,\cdot,\cdot)\) under the transport map \(\Phi_n\).

\noindent
The remaining mass comes from genuinely new tuples at level \(n+1\), namely
those for which at least one coordinate equals \(n\). Define
\[
A_d^{\partial}(n+1,Q,R)
=
\#\bigl\{
(x_1,\dots,x_d):
0\le x_i\le n,\ 
\exists i\text{ with }x_i=n,\ 
x_1\cdots x_d=Q(n+1)+R
\bigr\},
\]
for integers \(Q\ge0\) and \(0\le R<n+1\).

\begin{proposition}
For all integers \(Q\ge0\) and \(0\le R<n+1\), one has
\[
A_d(n+1,Q,R)
=
A_d^{\circ}(n+1,Q,R)
+
A_d^{\partial}(n+1,Q,R).
\]
\end{proposition}

\begin{proof}
The tuples
\[
(x_1,\dots,x_d),
\qquad
0\le x_i\le n,
\]
split uniquely into two disjoint classes:
\begin{itemize}
\item those with all coordinates \(<n\), which are precisely the inherited
interior tuples;
\item those with at least one coordinate equal to \(n\), which are precisely
the boundary tuples.
\end{itemize}

\noindent
The interior tuples contribute according to the transport map \(\Phi_n\), so
their contribution is exactly
\[
A_d^{\circ}(n+1,Q,R).
\]
The boundary tuples contribute exactly
\[
A_d^{\partial}(n+1,Q,R).
\]
Summing the two disjoint contributions gives the stated identity.
\end{proof}

\begin{corollary}[Mass balance]
The inherited interior mass satisfies
\[
\sum_{Q\ge0}\sum_{R=0}^{n}A_d^{\circ}(n+1,Q,R)
=
n^d,
\]
while the boundary mass satisfies
\[
\sum_{Q\ge0}\sum_{R=0}^{n}A_d^{\partial}(n+1,Q,R)
=
(n+1)^d-n^d.
\]
Hence
\[
(n+1)^d
=
n^d+\bigl((n+1)^d-n^d\bigr).
\]
\end{corollary}

\begin{proof}
There are \(n^d\) tuples with all coordinates strictly less than \(n\).
The full box at level \(n+1\) contains \((n+1)^d\) tuples, so the remaining
\[
(n+1)^d-n^d
\]
tuples have at least one coordinate equal to \(n\) and constitute the
boundary mass.
\end{proof}

\section{Special cases}

The case \(d=1\) is the one-dimensional decomposition of the integers
\[
0,1,\dots,n-1.
\]

\noindent
The case \(d=2\) recovers the Euclidean decomposition of the multiplication
table:
\[
A_2(n,q,r)
=
\#\{(i,j):0\le i,j<n,\ ij=qn+r\}.
\]

\noindent
The case \(d=3\) records the quotient--remainder distribution of triple
products in the cube
\[
0\le i,j,k<n:
\qquad
A_3(n,q,r)
=
\#\{(i,j,k):0\le i,j,k<n,\ ijk=qn+r\}.
\]

\noindent
The same transport law holds unchanged, but the occupancy geometry is now
governed by triple products rather than pair products.
In this sense, the multiplication table is the first nontrivial member of a
family of multiplicative transport arrays.

\enlargethispage*{2\baselineskip}
\section{Closing remark}

The insight is this:
\[
\text{transport is rank-independent, while occupancy is rank-dependent.}
\]
Multiplicative rank controls which integers occur as products in the box, and
with what multiplicity. Euclidean decomposition controls how occupied mass
moves when the base changes.

\clearpage
\setcounter{page}{1}
\setcounter{proposition}{3}
\setcounter{corollary}{2}
\let\remark\EDMTcomplementremark
\let\endremark\endEDMTcomplementremark

\begin{tikzpicture}[remember picture,overlay]
\node[
  anchor=north west,
  align=left,
  font=\footnotesize\sffamily,
  text=black!80
] at ([xshift=10mm,yshift=-8mm]current page.north west) {
  \textit{Source :} 15 septembre 2026. DOI de r\'ef\'erence : \href{https://doi.org/10.5281/zenodo.22759071}{10.5281/zenodo.22759071}.\\
  1 novembre 2026. \textit{Compl\'ement au canon.}
};
\end{tikzpicture}

\begin{proposition}[Zero product and first quotient row]
\ComplementStartMark{}For all integers \(n,d\ge1\),
\[
A_d(n,0,0)=n^d-(n-1)^d,
\]
and this number is odd. For \(1\le r<n\),
\[
A_d(n,0,r)=\tau_d(r),
\]
where
\[
\tau_d(r)=\#\{(a_1,\ldots,a_d)\in\mathbb Z_{>0}^d:a_1\cdots a_d=r\}.
\]
If \(r=\prod_p p^{\alpha_p}\) is its prime factorization, then
\[
\tau_d(r)=\prod_{p^{\alpha_p}\parallel r}
\binom{\alpha_p+d-1}{d-1}.
\]
\end{proposition}

\begin{proof}
A product in the zero-based box vanishes exactly when at least one coordinate
is zero. There are \(n^d\) tuples in total and \((n-1)^d\) with every
coordinate positive, proving the first formula. Consecutive integers have
opposite parity, hence \(n^d-(n-1)^d\) is odd.

For \(0<r<n\), every factor in a positive ordered factorization of \(r\) is
at most \(r<n\), so the box restriction is automatic. Thus the multiplicity
is precisely \(\tau_d(r)\). The prime-power formula follows by distributing
each exponent \(\alpha_p\) among the \(d\) ordered factors; the number of weak
compositions is \(\binom{\alpha_p+d-1}{d-1}\), independently for each prime.
\end{proof}

\noindent
For \(e\ge0\), let
\[
M_{e,n}(m)
=
\#\{(x_1,\ldots,x_e)\in\{0,\ldots,n-1\}^e:x_1\cdots x_e=m\},
\]
with the rank-zero convention \(M_{0,n}(m)=\ind{m=1}\).

\begin{theorem}[Exact boundary stratification]
For all \(n,d\ge1\) and \(m\ge0\),
\[
M_{d,n+1}(m)-M_{d,n}(m)
=
\sum_{j=1}^{d}
\binom dj
\ind{n^j\mid m}
M_{d-j,n}\!\left(\frac{m}{n^j}\right).
\]
For \(m=0\), divisibility \(n^j\mid0\) is understood in the usual sense.
\end{theorem}

\begin{proof}
Partition the newly admitted tuples by the exact number \(j\) of coordinates
equal to the new boundary value \(n\). Their positions can be chosen in
\(\binom dj\) ways. The remaining \(d-j\) old-range coordinates must have
product \(m/n^j\), which is possible exactly when \(n^j\mid m\), and then
there are \(M_{d-j,n}(m/n^j)\) choices. The strata are disjoint and exhaustive.
\end{proof}

\begin{corollary}[Zero-product boundary]
The new boundary contribution at product zero is
\[
A_d^{\partial}(n+1,0,0)
=(n+1)^d-2n^d+(n-1)^d
=
2\sum_{j=1}^{\lfloor d/2\rfloor}
\binom d{2j}n^{d-2j}.
\]
In particular, it is even.
\end{corollary}

\begin{proof}
The zero-product multiplicity at the new level is \((n+1)^d-n^d\), while the
inherited zero-product multiplicity is \(n^d-(n-1)^d\). Their difference gives
the first expression. Expanding the central second difference by the binomial
theorem, the odd-indexed terms cancel between \((n+1)^d\) and \((n-1)^d\),
while the \(k=0\) contribution \(2n^d\) is canceled by the central subtraction;
the even-indexed terms with \(k\ge2\) remain, giving the displayed sum.
\end{proof}

\begin{corollary}[Boundary support recursion]
Let
\[
P_e(n)=\{x_1\cdots x_e:0\le x_i<n\},
\qquad P_0(n)=\{1\}.
\]
Then
\[
P_d(n+1)
=
P_d(n)\cup\bigcup_{j=1}^{d}n^jP_{d-j}(n).
\]
Consequently \(P_d(n)\subseteq P_d(n+1)\), and for every fixed \(m\),
\(M_{d,n}(m)\) is nondecreasing in \(n\).
\end{corollary}

\begin{proof}
A boundary tuple with exactly \(j\) new coordinates has product \(n^jt\),
where \(t\in P_{d-j}(n)\); conversely every such value is realized by a
boundary tuple. Adding the inherited support gives the set identity. The
monotonicity statements follow from inclusion of the old box in the new one.
\end{proof}

\begin{theorem}[Prime-divisible block rotation]
Let \(p\) be prime and \(d=pt\) with \(t\ge1\). For every \(n\ge1\) and
\(m\ge0\),
\[
M_{d,n}(m)
\equiv
\begin{cases}
M_{t,n}(a) \pmod p, & m=a^p\text{ for some }a\in\mathbb Z_{\ge0},\\
0 \pmod p, & m\text{ is not a }p\text{-th power}.
\end{cases}
\]
The nonnegative root \(a\), when it exists, is unique.
\end{theorem}

\begin{proof}
Divide the \(d\) coordinates into \(p\) successive blocks of length \(t\) and
cyclically rotate the blocks. Each orbit in a fixed product fibre has size
\(1\) or \(p\). Nonfixed orbits contribute zero modulo \(p\). A tuple is fixed
exactly when all blocks are identical. If the common block has product \(a\),
the full product is \(a^p\), and there are exactly \(M_{t,n}(a)\) possible
common blocks.
\end{proof}

\begin{corollary}[Prime-power rank]
If \(d=p^s\) with \(p\) prime and \(s\ge1\), then
\[
M_{d,n}(m)
\equiv
\#\{a:0\le a<n,\ a^d=m\}
\pmod p.
\]
Hence exactly \(n\) product fibres have multiplicity nonzero modulo \(p\),
namely the fibres of \(0^d,1^d,\ldots,(n-1)^d\), and each is congruent to
\(1\pmod p\).
\end{corollary}

\begin{proof}
Iterate the block-rotation reduction through the successive \(p\)-th roots
until rank one. At rank one every value \(a\in\{0,\ldots,n-1\}\) has
multiplicity one, and the powers \(a^d\) are distinct for nonnegative \(a\).
\end{proof}

\begin{proposition}[Two rank-three congruences]
For every \(n\ge1\) and \(m\ge0\),
\[
M_{3,n}(m)
\equiv
\#\{(a,b):0\le a,b<n,\ a^2b=m\}
\pmod2,
\]
while
\[
M_{3,n}(m)
\equiv
\ind{m=a^3\text{ for some }0\le a<n}
\pmod3.
\]
\end{proposition}

\begin{proof}
Modulo two, swap the first two coordinates. Nonfixed triples pair off and the
fixed triples are exactly \((a,a,b)\). Modulo three, cyclically rotate all
three coordinates; only constant triples survive.
\end{proof}

\noindent
For \(n\ge2\) and \(m>0\), let \(\lambda_n(m)\) be the least number of
factors from \(\{2,\ldots,n-1\}\) whose product is \(m\), with
\(\lambda_n(1)=0\) and \(\lambda_n(m)=\infty\) when no such factorization
exists.

\noindent
For use below, extend the support indicator from the canonical paper by
declaring
\[
S_d(n,m)=0 \qquad \text{for } m>(n-1)^d.
\]
Thus \(S_d(n,m)\) is defined for every \(m\ge0\).

\begin{theorem}[Support across multiplicative rank]
For every \(n\ge2\),
\[
P_d(n)\subseteq P_{d+1}(n),
\]
and the inclusion is strict when \(n\ge3\). For \(m>0\),
\[
S_d(n,m)=1
\quad\Longleftrightarrow\quad
\lambda_n(m)\le d.
\]
Consequently a fixed positive integer occurs at some multiplicative rank if
and only if every prime divisor of it is strictly less than \(n\).
\end{theorem}

\begin{proof}
The factor \(1\) is admissible, so appending it preserves any represented
product. If \(n\ge3\), the product \((n-1)^{d+1}\) occurs at rank \(d+1\) and
exceeds the rank-\(d\) maximum \((n-1)^d\), giving strict inclusion.

For positive products, remove every factor equal to \(1\). A supported
\(d\)-tuple leaves a factorization by at most \(d\) factors in
\(\{2,\ldots,n-1\}\); conversely any such factorization can be padded with
ones. The prime-divisor criterion follows by factoring into primes.
\end{proof}

\begin{corollary}[Exact support cardinalities at bases three through six]
Let \(C_d(n)=|P_d(n)|\). For every \(d\ge1\),
\[
C_d(3)=d+2,
\qquad
C_d(4)=1+\binom{d+2}{2},
\]
\[
C_d(5)=1+(d+1)^2,
\qquad
C_d(6)=1+\frac{(d+1)(d+2)(2d+3)}6.
\]
\end{corollary}

\begin{proof}
The additional \(1\) in every formula is the zero product. At base \(3\),
positive products are exactly \(2^a\) with \(0\le a\le d\). At base \(4\),
positive products are \(2^a3^b\) with \(a+b\le d\), giving
\(\binom{d+2}{2}\) exponent pairs.

At base \(5\), the factor \(4=2^2\) makes the minimal number of nonunit
factors for \(2^a3^b\) equal to \(\lceil a/2\rceil+b\); summing the admissible
exponents gives \((d+1)^2\). At base \(6\), the additional factor \(5\) gives
\(2^a3^b5^c\) with \(\lceil a/2\rceil+b+c\le d\). Summing over
\(s=b+c\) gives
\[
\sum_{s=0}^{d}(s+1)\bigl(2(d-s)+1\bigr)
=
\frac{(d+1)(d+2)(2d+3)}6.
\]
\end{proof}

\noindent
For the next statement only, use the positive-indexed support
\[
P_e^+(N)=\{a_1\cdots a_e:1\le a_i\le N\},
\qquad P_0^+(N)=\{1\}.
\]

\begin{theorem}[Incoming-base boundary candidates]
Let \(N\ge2\) and \(d\ge2\). The distinct positive product values represented
by newly admitted tuples at incoming base \(N\) are exactly
\[
N P_{d-1}^+(N).
\]
Moreover,
\[
P_d^+(N)\setminus P_d^+(N-1)
\subseteq
N P_{d-1}^+(N),
\]
and equality holds if and only if \(N\) is prime.
\end{theorem}

\begin{proof}
A newly admitted positive tuple has at least one coordinate equal to \(N\), so
its product is \(Nv\) with \(v\in P_{d-1}^+(N)\). Conversely every such
\(Nv\) is realized by choosing a representation of \(v\) and adjoining the
factor \(N\). Thus the candidate set is exact.

If \(N=p\) is prime, no positive product of factors strictly below \(p\) is
divisible by \(p\), so none of the boundary candidates occurs previously. If
\(N\) is composite, write \(N=ab\) with \(1<a,b<N\). Then the candidate
\(N=N\cdot1^{d-1}\) is already represented at level \(N-1\), so the inclusion
is strict.
\end{proof}

\begin{proposition}[Zero-based rank-two boundary geometry]
At rank two, the boundary contribution in the transition from base \(n\) to
base \(n+1\) is
\[
A_2^{\partial}(n+1,Q,R)
=
2\ind{(Q,R)=(0,0)}
+2\ind{Q+R=n,\ 0\le Q\le n-2}
+\ind{(Q,R)=(n-1,1)}.
\]
\end{proposition}

\begin{proof}
The new tuples are \((n,j)\) and \((j,n)\) for \(0\le j<n\), together with
\((n,n)\). The two tuples with \(j=0\) give product zero and hence multiplicity
two at \((0,0)\). For \(1\le j\le n\),
\[
nj=(j-1)(n+1)+(n+1-j),
\]
so the new address satisfies \(Q+R=n\). For \(1\le j<n\) the transposed
boundary tuples are distinct and contribute two; at \(j=n\) they coincide at
the corner, giving the single contribution at \((n-1,1)\).
\end{proof}

\begin{remark}
This is the zero-based counterpart of the positive-indexed border geometry in
the preceding note: the coordinate transport is universal, while the boundary
injection records the chosen witness convention.
\ComplementEndMark{}
\end{remark}


\clearpage
\section*{Bibliographical note}
\noindent\textit{20 December 2026.}

The preceding canonical paper and the \emph{Compl\'ement au canon}
retain their respective texts and statement numbering. The following
connections are recorded separately.

\subsection*{Multiplicity and rank}

The rank-two array is the one introduced in \emph{Euclidean Decomposition
of the Multiplication Table}~\cite{opening}; its positive cell counts and
support are described in \emph{Divisor--Window Formula for the Euclidean
Decomposition of the Multiplication Table}~\cite{window} and
\emph{The Support of the Euclidean Decomposition of the Multiplication
Table}~\cite{support}. The two-dimensional update in
\emph{Euclidean Transport Update for the Multiplication Table}~\cite{update}
uses positive factors and is a special case of the coordinate transport,
with a different boundary injection.

The first quotient row of the zero-based array contains the classical
Piltz divisor functions \(\tau_d(r)\), \(1\le r<n\).
For \(d=2,3,4,5\) these are A000005~\cite{a000005},
A007425~\cite{a007425}, A007426~\cite{a007426} and
A061200~\cite{a061200}. The full rank-two product multiplicities
\(M_{2,n}(m)\) form row \(n\) of A399086~\cite{a399086}.
At rank three the zero-product multiplicity
\[
 n^3-(n-1)^3=3n(n-1)+1=\operatorname{A003215}(n-1)
\]
is a centered hexagonal number (A003215~\cite{a003215}).

\subsection*{Prime-exponent coefficients}

For \(n\ge2\), choose a prime-exponent coordinate system with one coordinate
for each prime below \(n\). Write \(v(a)\) for the exponent vector of
a positive integer supported on these primes. Set
\[
 F_n(\mathbf X)=\sum_{a=1}^{n-1}\mathbf X^{v(a)}.
\]
Then, for positive products supported on those primes,
\[
 M_{d,n}(m)=[\mathbf X^{v(m)}]F_n(\mathbf X)^d.
\]
All other positive products have multiplicity zero. The zero product is
counted separately by \(n^d-(n-1)^d\).

On increasing the base, enlarge the coordinate system if \(n\) is prime.
Then \(F_{n+1}=F_n+\mathbf X^{v(n)}\); the binomial expansion of
\(F_{n+1}^d-F_n^d\) gives exactly the positive-product boundary strata.
For a prime \(p\), reduction modulo \(p\) gives
\[
 F_n(\mathbf X)^{pt}\equiv F_n(\mathbf X^p)^t\pmod p,
\]
where \(\mathbf X^p\) means taking the \(p\)-th power of each variable.
This is the coefficient formulation of the complement's block-rotation
congruence for positive products.
\clearpage
\subsection*{Two regimes for support growth}

For \(n\ge2\), the rank-two and rank-three support cardinalities are
\[
 C_2(n)=1+\operatorname{A027424}(n-1),\qquad
 C_3(n)=\operatorname{A027426}(n-1)
       =1+\operatorname{A027425}(n-1).
\]
Here A027424~\cite{a027424} and A027425~\cite{a027425} count
distinct positive products of two and three factors, respectively;
A027426~\cite{a027426} includes zero at rank three.

For fixed multiplicative rank and increasing base,
\(C_d(n)-1\) is precisely the distinct-product count in a generalized
multiplication table with positive factors bounded by \(n-1\).
The classical rank-two problem is treated by Ford~\cite{ford2008};
higher-dimensional counts, in equal and unequal factor windows, are
studied by Koukoulopoulos~\cite{kouk2010,kouk2014}.

In the other regime, fix \(n\ge3\) and vary the multiplicative rank \(d\).
Put \(s=\#\{p:p\text{ prime},\ p<n\}\) and
\[
 V_n=\{v(a):1\le a<n\}\subset\mathbb Z_{\ge0}^{s},
 \qquad \Delta_n=\operatorname{conv}(V_n).
\]
Unique prime factorization identifies the positive products with a
finite sumset:
\[
 C_d(n)-1=|\underbrace{V_n+\cdots+V_n}_{d\ \mathrm{copies}}|.
\]
The set \(V_n\) contains zero and every standard basis vector, since
\(1\) and every prime below \(n\) are admitted factors. Consequently its
difference lattice is the whole \(\mathbb Z^s\), and its convex hull is
full-dimensional. Khovanskii's theorems on sums of finite sets
\cite{khovanskii1992} therefore imply that, for each such fixed \(n\),
\[
 C_d(n)-1\quad\text{is eventually a polynomial in }d
 \text{ of degree }s,
\]
with leading coefficient \(\operatorname{vol}_s(\Delta_n)\), the ordinary
volume in the prime-exponent lattice coordinates. In particular,
\[
 C_d(n)-1\sim\operatorname{vol}_s(\Delta_n)d^s
 \qquad(d\to\infty).
\]
At \(n=2\), the support is exactly \(\{0,1\}\) for every positive rank.

The complement's base-three through base-six formulas thus give explicit
low-base instances of polynomial support growth, valid already at rank
one. In OEIS notation, the last three read
\[
 \begin{aligned}
 C_d(4)&=1+\operatorname{A000217}(d+1),\\
 C_d(5)&=1+\operatorname{A000290}(d+1),\\
 C_d(6)&=1+\operatorname{A000330}(d+1),
 \end{aligned}
\]
where A000217~\cite{a000217}, A000290~\cite{a000290} and
A000330~\cite{a000330} are the triangular, square and square-pyramidal
numbers, respectively.


\begin{thebibliography}{9}

\bibitem{HK1}
Fr\'ed\'eric D.\,W. Heidenthal-K\"onig
\textit{in} \textsc{Dialogue},
\emph{Euclidean Decomposition \\of the Multiplication Table}, 2026.

\bibitem{HK2}
Fr\'ed\'eric D.\,W. Heidenthal-K\"onig
\textit{in} \textsc{Dialogue},
\emph{Euclidean Transport Update \\for the Multiplication Table}, 2026.

\end{thebibliography}

\clearpage
\begin{thebibliography}{B99}
\bibitem[B1]{opening}
Fr\'ed\'eric D.\,W. Heidenthal-K\"onig, \emph{Euclidean Decomposition of the Multiplication Table}, 2026. \href{https://doi.org/10.5281/zenodo.18960358}{doi:10.5281/zenodo.18960358}. Hexagon: \href{https://hexagonmath.org/2612.03036v2}{2612.03036v2}.

\bibitem[B2]{window}
Fr\'ed\'eric D.\,W. Heidenthal-K\"onig, \emph{Divisor--Window Formula for the Euclidean Decomposition of the Multiplication Table}, 2026. \href{https://doi.org/10.5281/zenodo.18991381}{doi:10.5281/zenodo.18991381}. Hexagon: \href{https://hexagonmath.org/2612.03041v2}{2612.03041v2}.

\bibitem[B3]{support}
Fr\'ed\'eric D.\,W. Heidenthal-K\"onig, \emph{The Support of the Euclidean Decomposition of the Multiplication Table}, 2026. \href{https://doi.org/10.5281/zenodo.19102497}{doi:10.5281/zenodo.19102497}. Hexagon: \href{https://hexagonmath.org/2612.03046v1}{2612.03046v1}.

\bibitem[B4]{update}
Fr\'ed\'eric D.\,W. Heidenthal-K\"onig, \emph{Euclidean Transport Update for the Multiplication Table}, 2026. \href{https://doi.org/10.5281/zenodo.19121230}{doi:10.5281/zenodo.19121230}. Hexagon: \href{https://hexagonmath.org/2612.04041v1}{2612.04041v1}.

\bibitem[B5]{a000005}
OEIS Foundation Inc., A000005 (number of divisors). \url{https://oeis.org/A000005}.

\bibitem[B6]{a007425}
OEIS Foundation Inc., A007425 (ordered three-factorizations). \url{https://oeis.org/A007425}.

\bibitem[B7]{a007426}
OEIS Foundation Inc., A007426 (ordered four-factorizations). \url{https://oeis.org/A007426}.

\bibitem[B8]{a061200}
OEIS Foundation Inc., A061200 (ordered five-factorizations). \url{https://oeis.org/A061200}.

\bibitem[B9]{a399086}
OEIS Foundation Inc., A399086 (zero-based product multiplicities). \url{https://oeis.org/A399086}.

\bibitem[B10]{a003215}
OEIS Foundation Inc., A003215 (centered hexagonal numbers). \url{https://oeis.org/A003215}.

\bibitem[B11]{a027424}
OEIS Foundation Inc., A027424 (distinct positive pair products). \url{https://oeis.org/A027424}.

\bibitem[B12]{a027425}
OEIS Foundation Inc., A027425 (distinct positive triple products). \url{https://oeis.org/A027425}.

\bibitem[B13]{a027426}
OEIS Foundation Inc., A027426 (distinct nonnegative triple products). \url{https://oeis.org/A027426}.

\bibitem[B14]{ford2008}
K.~Ford, The distribution of integers with a divisor in a given interval, \emph{Annals of Mathematics} (2) \textbf{168} (2008), 367--433. \href{https://doi.org/10.4007/annals.2008.168.367}{doi:10.4007/annals.2008.168.367}.

\bibitem[B15]{kouk2010}
D.~Koukoulopoulos, \emph{Generalized and restricted multiplication tables of integers}, Ph.D. thesis, University of Illinois at Urbana-Champaign, 2010.

\bibitem[B16]{kouk2014}
D.~Koukoulopoulos, On the number of integers in a generalized multiplication table, \emph{Journal f\"ur die reine und angewandte Mathematik} \textbf{689} (2014), 33--99. \href{https://doi.org/10.1515/crelle-2012-0064}{doi:10.1515/crelle-2012-0064}.

\bibitem[B17]{khovanskii1992}
A.~G. Khovanskii, Newton polyhedron, Hilbert polynomial, and sums of finite sets, \emph{Functional Analysis and Its Applications} \textbf{26} (1992), 276--281. \href{https://doi.org/10.1007/BF01075048}{doi:10.1007/BF01075048}.

\bibitem[B18]{a000217}
OEIS Foundation Inc., A000217 (triangular numbers). \url{https://oeis.org/A000217}.

\bibitem[B19]{a000290}
OEIS Foundation Inc., A000290 (squares). \url{https://oeis.org/A000290}.

\bibitem[B20]{a000330}
OEIS Foundation Inc., A000330 (square-pyramidal numbers). \url{https://oeis.org/A000330}.

\end{thebibliography}
\end{document}